\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype,array}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false,unicode]{hyperref}
\definecolor{darkink}{HTML}{142E42}
\definecolor{tealink}{HTML}{00665F}
\definecolor{slateink}{HTML}{415C70}
\definecolor{lightrule}{HTML}{A9BDBE}
\colorlet{navy}{darkink}\colorlet{ink}{darkink}
\colorlet{greenblue}{tealink}\colorlet{accent}{tealink}
\colorlet{hair}{lightrule}\colorlet{rulec}{lightrule}
\colorlet{muted}{slateink}\colorlet{soft}{slateink}
\definecolor{rust}{HTML}{983D21}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Qizheng Duan},pdftitle={Cubical packings and coordinate matchings for finite sup-norm orbits},pdfsubject={Preprint, 3 January 2027},pdfkeywords={Supremum norm, nonexpansive maps, periodic orbits, matchings, Lean},colorlinks=true,urlcolor=tealink,citecolor=tealink,linkcolor=tealink,hypertexnames=false}
\newtheoremstyle{entry}{8pt}{8pt}{\itshape}{}{\bfseries\color{darkink}}{.}{.45em}{}
\theoremstyle{entry}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cube}{\{0,1\}^n}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\code}[1]{{\small\texttt{#1}}}

\newcommand{\reviewhead}{%
\thispagestyle{titlepage}%
\noindent{\sffamily\small\bfseries\color{tealink}\MakeUppercase{Metric fixed point theory}}\hfill
{\sffamily\small\color{slateink}Working paper}\par
\vspace{3pt}\noindent{\color{tealink}\rule{\linewidth}{0.72pt}}\par\vspace{6pt}
{\raggedright\color{darkink}\fontsize{20}{23.5}\selectfont\bfseries\noindent Cubical packings and coordinate\\matchings for finite sup-norm orbits\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\color{darkink}Qizheng Duan}\hfill
{\sffamily\footnotesize \href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}
\noindent{\small School of Future Technology, University of Science and Technology of China\\
Hefei, Anhui 230026, China\enspace $\cdot$\enspace
\href{mailto:duanqizheng@mail.ustc.edu.cn}{\nolinkurl{duanqizheng@mail.ustc.edu.cn}}}\par
\vspace{7pt}\noindent{\color{lightrule}\rule{\linewidth}{0.5pt}}\par\vspace{3pt}
\begingroup\small
\noindent\textsf{\bfseries\color{tealink}Abstract.}\enspace
For a nonexpansive map on $\ell_\infty^n$ with $n\ge 1$,
how many disjoint pairs in a periodic orbit must attain their distance in a prescribed
coordinate? For an orbit of size $m$ the exact guarantee is
$\max\{0,m-2^{n-1}\}$. A single binary labelling gives the matchings
in all directions. At $m=2^n$ their involutions commute and together act
transitively. The construction applies to any finite transitive abelian
isometry action. Starting with Zhu's separating signs, we impose all
signs prescribed by pairs that cannot be prolonged at either end.
If $k_a$ coordinates never witness a distance from $a$ to a distinct
point, the labels extend to disjoint subcubes of dimensions $k_a$.
We formalize the weighted counting bound, the contact matchings, their
sharpness and the action at equality in Lean~4.
\par\medskip\noindent\textsf{\bfseries\color{tealink}Keywords.}\enspace Supremum norm, nonexpansive maps, periodic orbits, matchings, Lean.\par
\smallskip\noindent\href{https://github.com/DamienHarry/sup-norm-orbits/tree/v1.1.0}{\sffamily\footnotesize Verification materials\enspace $\cdot$\enspace sup-norm-orbits \enspace v1.1.0}\par
\endgroup\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightrule}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{titlepage}{\fancyhead{}\renewcommand{\headrule}{}}
\begin{document}
\reviewhead
\section{What the period bound leaves open}

An orbit of a nonexpansive map is particularly rigid once it closes.
The distance between two points can only decrease under iteration,
yet after a full period it returns to its original value. Hence the
cyclic shift is an isometry of the orbit. The classical period question
asks how many points such an orbit can contain
\cite{LSS,Nussbaum}. Zhu's separating-sign theorem
\cite{Zhu} yields the sharp bound $2^n$ in the supremum norm.

Here we ask what a large orbit forces \emph{in each coordinate}.
For instance, a four-cycle in the sup-norm plane has to admit two disjoint
horizontal contacts and two disjoint vertical contacts. The two pairings
can be realized on the same four labels. The lengths of the contacts
need not coincide. For example, in the cyclic order
$(0,0),(2,0),(0,1),(2,1)$ the step distances are $2$ and the
opposite distances are $1$. The shift preserves the metric. The
horizontal pairing has length $2$ on both edges and the vertical
pairing has length $1$ on both.

Throughout, $G$ is a finite abelian group of order $m$, and
$a\mapsto z_a$ is an injection into $\R^n$ satisfying
\begin{equation}\label{inv}
 d_{a+t,b+t}=d_{ab},\qquad d_{ab}:=\norm{z_a-z_b}
 \qquad(a,b,t\in G).
\end{equation}
A transitive abelian action has this form after taking the quotient by
the stabilizer of one point. For $a\ne b$, a coordinate $i$ is a
\emph{witness from $a$ to $b$} if $z_{a,i}-z_{b,i}=d_{ab}$. A
\emph{contact in direction $i$} is an unordered pair for which one of
the two orientations has this property. In particular, a contact may
belong to more than one direction. A matching in direction $i$ is a
set of such contacts with no shared endpoints.

\begin{thm}[Separating signs, Zhu {\cite{Zhu}}]\label{input}
Under \eqref{inv} there is a map $s:G\to\cube$ such that for every
distinct pair one can order the endpoints $a,b$ and choose a coordinate
$i$ with
\[
 z_{a,i}-z_{b,i}=d_{ab},\qquad s_{a,i}=1,\qquad s_{b,i}=0.
\]
\end{thm}

We call such a map separating. This is the only input about the abelian
action needed for the packing and matching arguments. In particular the
value of the period bound alone would not give us the witness in the
last display.

\section{Prescribed signs and free coordinates}

Call $\{a,b\}$ \emph{extreme} if $a\ne b$ and no third point $c$
satisfies either $d_{ac}=d_{ab}+d_{bc}$ or $d_{bc}=d_{ba}+d_{ac}$.
For every extreme pair, prescribe a $1$ at the higher endpoint and a $0$
at the lower endpoint in \emph{every} witnessing coordinate. Let $C_a$
be the subset of $\cube$ satisfying the prescriptions at $a$. A priori
one must check both consistency at a single point and compatibility
across all points.

\begin{lem}[Normalization]\label{normalize}
There is a separating map $s$ with $s_a\in C_a$ for all $a$.
In particular the $C_a$ have distinct representatives.
\end{lem}
\begin{proof}
Start with the map in Theorem~\ref{input}. At $(a,i)$ collect the
requests from all incident pairs, including the nonextreme ones.
If there is just one requested bit, use it. If there are two, retain
the old bit. If there are none, use either bit. Each witness that
previously separated a pair still separates it. Indeed, the requested
bit at either endpoint was already the old bit.

Suppose now that $i$ witnesses from $a$ to $b$ and there is an opposite
request at $a$, made by a witness from $c$ to $a$. Then
\[
 d_{ca}+d_{ab}=z_{c,i}-z_{b,i}\le d_{cb}\le d_{ca}+d_{ab}.
\]
The left side is positive, so $c\ne b$, and equality prolongs the
pair. An opposite request at $b$ prolongs it at the other end.
Thus every prescription from an extreme pair is unambiguous.
The repaired labels satisfy them all and are distinct by separation.
\end{proof}

For a label $a$, let $I_a$ consist of those coordinates witnessing
no pair incident to $a$ in either orientation. Put $k_a=|I_a|$.
The distinction between an unused coordinate and one absent from
diameter pairs matters. A short pair can still require the latter
coordinate for separation.

\begin{thm}[Packing with prescribed cells]\label{packing}
One can choose subcubes $B_a\subseteq C_a$ of dimension $k_a$ that
are pairwise disjoint. In particular, for each $D\subseteq G$,
\[
 \sum_{a\in D}2^{k_a}\le \left|\bigcup_{a\in D}C_a\right|,
 \qquad
 \sum_{a\in G}2^{k_a}\le 2^n.
\]
If $m=2^n$, every coordinate witnesses a distance at every point.
\end{thm}
\begin{proof}
Use Lemma~\ref{normalize} and set
$B_a=\{v\in\cube:v_i=s_{a,i}\text{ for }i\notin I_a\}$.
No prescription constrains a coordinate of $I_a$. For $a\ne b$,
a separating witness lies outside both $I_a$ and $I_b$, and the
two subcubes fix opposite bits there. Thus they are disjoint,
irrespective of any overlap between $C_a$ and $C_b$. Count their
vertices. When $m=2^n$, even one $k_a>0$ would exceed the available
number of vertices.
\end{proof}

The same labels prescribe outward motions. Write
$\sigma_{a,i}=2s_{a,i}-1$, choose arbitrary $r_a\ge 0$ and put
$y_a=z_a+r_a\sigma_a$. For $a\ne b$,
\begin{equation}\label{push}
 \norm{y_a-y_b}=d_{ab}+r_a+r_b.
\end{equation}
Indeed the triangle inequality gives the upper bound, and both
endpoints move outwards in a separating coordinate, giving equality.
The radii can be chosen independently. With unequal radii, the new
distances need not satisfy \eqref{inv}.

\section{Matchings in every direction}

For $1\le i\le n$ let $F_i$ flip the $i$th bit of a word.
The next count uses the set of normalized words itself, taking one
word per point even when the packing permits many choices.

\begin{thm}[Directional matchings]\label{direction}
If $n\ge 1$, each coordinate $i$ admits at least
$\max\{0,m-2^{n-1}\}$ pairwise disjoint contacts. The matchings for
all $i$ arise from a common labelling. If $m=2^n$, they are perfect
and the associated involutions commute and act transitively together.
For every fixed $i$ and each $1\le m\le 2^n$, the lower bound on the
maximum size of a matching in direction $i$ is sharp.
\end{thm}
\begin{proof}
Let $B=s(G)$ for the separating map supplied by Lemma~\ref{normalize}.
The set $B\cap F_i(B)$ is invariant under the fixed-point-free
involution $F_i$. If $s_b=F_i(s_a)$, the only differing bit is $i$,
so a separating witness must occur in coordinate $i$. Pulling the
two-element orbits back by $s$ gives disjoint contacts.
Write $E_i(B)$ for the number of complete $i$-edges in $B$. In
the partition of the whole cube into $2^{n-1}$ parallel edges,
an occupied edge contributes one or two vertices. Counting once
for every edge, adding one for each complete edge and subtracting
one for each empty edge gives the identity
\begin{equation}\label{balance}
 E_i(B)+2^{n-1}=m+E_i(B^{\mathrm c}).
\end{equation}
In particular $E_i(B)\ge m-2^{n-1}$. Equality in this last
inequality means exactly that no edge of the partition is empty.
At $m=2^n$, the labelling is bijective. Conjugating the flips by
this bijection proves the assertion about the involutions.
It does not require them to preserve the original metric.

For sharpness, choose binary vertices. If $m\le 2^{n-1}$, take
all $m$ in the layer $v_i=0$. Otherwise take every vertex in this
layer and exactly $m-2^{n-1}$ vertices in the opposite layer. Every
$i$-contact uses a vertex from the latter, giving the matching upper
bound. Distinct binary vertices have distance one, so a cyclic ordering
of the chosen vertices satisfies \eqref{inv}.
\end{proof}

\paragraph{A five-point example.}
Consider $000,001,010,011,101$ in the three-cube.
There are four vertices in the first layer and one in the second.
The first coordinate can therefore support at most one disjoint pair.
The common labelling by the displayed words yields the following
pairs, obtained by flipping a single bit.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Coordinate & First pair & Second pair\\
\midrule
$1$ & $001\leftrightarrow 101$ & \\
$2$ & $000\leftrightarrow 010$ & $001\leftrightarrow 011$\\
$3$ & $000\leftrightarrow 001$ & $010\leftrightarrow 011$\\
\bottomrule
\end{tabular}
\end{center}
The word $001$ occurs in all three rows. Disjointness is required
within a row. A single label serves all rows.

\section{Observed orbits and attainable periods}

Let $T:X\to X$ be a self-map of a set. Suppose $x$ has positive
least period $p$ and $f:X\to\R^n$ is injective on its orbit. Assume
for all points $u,v$ on this orbit that
\[
 \norm{f(Tu)-f(Tv)}\le\norm{f(u)-f(v)}.
\]
For $a\in\Z/p\Z$ write $z_a=f(T^a x)$, using any nonnegative
representative. Minimality and injectivity separate the $p$ points.
Iterating the last inequality $p$ times brings each distance back
to its original value. Every inequality in that chain is therefore
an equality, so \eqref{inv} holds. Theorems~\ref{packing}
and~\ref{direction} apply with $m=p$. In particular $p\le2^n$,
without requiring an embedding of the whole state space.

\begin{cor}[Period spectrum]\label{period}
As both the nonexpansive self-map of $\ell_\infty^n$ and the point
vary, the positive least periods are exactly $1,2,\ldots,2^n$.
\end{cor}
\begin{proof}
Take $f$ to be the identity for the upper bound. Conversely, choose
$p$ distinct binary vertices $v_a$, indexed cyclically. As in the
vertex extension of \cite{Zhu}, set
\[
 T_i(y)=\min_{a\in\Z/p\Z}\bigl(v_{a+1,i}+\norm{y-v_a}\bigr).
\]
Each summand is 1-Lipschitz. Evaluating at a minimizing index for one
point, then reversing the points, proves the same bound for the
minimum. At $v_b$ the term $a=b$ gives $v_{b+1,i}$, and every other
term is at least one. Thus $T(v_b)=v_{b+1}$. Since the chosen
vertices are distinct, the period is $p$. This extension also realizes
every sharpness example from Theorem~\ref{direction} as a periodic
orbit in the full space. For $n=0$ the space is a singleton and the
only positive period is one.
\end{proof}

\section{Formal verification}\label{formal}

The development separates the orbit geometry from finite counting.
We describe the interfaces because a count of endpoints alone does
not determine a matching on the original labels.

\paragraph{One use of the group structure.}
For finite abelian labels we use \code{SupPeriods.signs\_full}
from Zhu's pinned sources. The proof of \code{abelian\_code} translates
its oriented witnesses to the predicate \code{Separates} and normalizes
the remaining signs. The orientation matters in \eqref{push}.
Injectivity of the label map alone would only say that two words differ
somewhere. It would give no control of the distance in that coordinate.
The proofs of \code{normalize}, \code{packed} and \code{axis\_contact}
do not require a group operation. They apply as soon as the indicated
separation hypothesis is available.

\paragraph{Different dimensions at different points.}
The free bits of $a$ form a subtype \code{Spare}$(a)$ of the coordinate
type. The input type of \code{fill} thus depends on $a$.
To count the whole family, the proof packages the inputs as
\[
  (a,u)\in\coprod_{a\in D}\{0,1\}^{I_a}.
\]
Equality of the filled words forces equality of the first components
by separation. After identifying these components we can compare the
functions $u$ in a common type, by evaluating at the free coordinates.
The image of this injection lies in the cell union, so one application
of the finite sum formula for a dependent disjoint union proves the
weighted inequality for every $D$.

\paragraph{Keeping the endpoints distinct.}
Orient a complete edge by its zero bit. Its starting word $v$ and
a Boolean $b$ specify one of its two endpoints. An equality of endpoints
first determines $b$ by looking at bit $i$. Applying $F_i$ if $b=1$
then recovers $v$. The resulting injection lands in $s(G)$. Only
there do we use the inverse of $s$ on its image. In particular no
choice made outside the code can affect the matching.
The predicate \code{HasMatching} requires an embedding
\[
  \{0,\ldots,q-1\}\times\{0,1\}\hookrightarrow G
\]
and a distance identity for each of the $q$ edges. In the upper bound
for the binary example, one selects the upper endpoint of each edge.
The embedding ensures that all selected endpoints are distinct.
Thus \code{sharp\_matchings} quantifies over \emph{all} matchings in a
coordinate, including contacts that are not single-bit flips.

\paragraph{The equality case.}
Conjugating a bit flip by the equivalence $G\simeq\cube$ gives
\code{step}. The lemma \code{walk\_bits} evaluates a list of distinct
steps at a single coordinate. It changes precisely the bits in the
list. Listing the indices on which $s_a$ and $s_b$ disagree therefore
produces a path from $a$ to $b$ without repeated indices. This argument
also covers the empty list when $a=b$.

\begin{center}
\small
\begin{tabular}{@{}p{0.37\linewidth}p{0.56\linewidth}@{}}
\toprule
Statement & Entry in \code{OrbitCells}\\
\midrule
Lemma~\ref{normalize} & \code{representatives}\\
Theorem~\ref{packing} & \code{packed}, \code{weighted\_hall}\\
Equation~\eqref{push} & \code{variable\_lengths}\\
Edge balance & \code{matching\_balance}\\
Disjoint contacts & \code{disjoint\_matchings}, \code{contact\_lower}\\
Sharpness & \code{sharp\_matchings}\\
Commuting action & \code{saturated\_action}\\
Observation and spectrum & \code{observed\_orbit}, \code{spectrum}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Reproduction.}
The \href{https://github.com/DamienHarry/sup-norm-orbits/tree/v1.1.0}{verification archive}
(\code{DamienHarry/sup-norm-orbits}, version 1.1.0)
keeps the upstream modules and their Apache 2.0 notices.
With Lean 4.36.0 and the pinned Mathlib revision, run
\code{lake exe cache get}, \code{lake build Check} and
\code{lake env lean Check.lean} in \code{Project}.
The standalone source \code{Combined.lean} checks the same 30
declarations in dependency order. Both runs report only propositional
extensionality, classical choice and quotient soundness among their
axioms. The finite tests independently check all 31 choices of
dimension and period for $0\le n\le4$ and $1\le p\le2^n$,
and the edge balance for every nonempty vertex set through dimension
three. The proof of sharpness works for arbitrary $n$ and $m$.

\end{document}